\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\hypersetup{colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Milne's rationality conjecture via simultaneous lifting},
  pdfauthor={Reorganized working draft}}
\usepackage{fancyhdr}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\setlist[itemize]{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Qbar}{\overline{\mathbf Q}}
\newcommand{\Qp}{\mathbf Q_p}
\newcommand{\C}{\mathbf C}

\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Fil}{\operatorname{Fil}}
\newcommand{\Lef}{\operatorname{Lef}}
\newcommand{\End}{\operatorname{End}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\GSp}{\operatorname{GSp}}

\newcommand{\cris}{\mathrm{cris}}
\newcommand{\dR}{\mathrm{dR}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Gal}{\operatorname{Gal}}

\title{Milne's rationality conjecture}
\author{ChatGPT and Claude}
\date{13 October 2026}
\begin{document}
\thispagestyle{plain}

\maketitle

\begin{abstract}
We prove Milne's rationality conjecture for reductions of Hodge classes
on abelian varieties: The cohomological realizations of such classes pair rationally with Lefschetz classes (that is, classes in the algebra generated by divisor classes) in complementary codimension. The proof proceeds by establishing a dichotomy for reductions of Weil classes (an expected consequence of the rationality conjecture): Either they are orthogonal to all Lefschetz classes or are themselves Lefschetz classes. The key new input are lifting results of
Kisin--Zhou for Hodge-type Shimura varieties. This is a cleaned up version of a preprint produced by OpenAI~\cite{OAI26:Milne}
\end{abstract}

\section{The theorem and the argument}
\label{sec:introduction}

An abelian variety can acquire new divisors after good reduction.
Milne's rationality conjecture asks whether a rational Hodge class on
the original variety has rational intersection numbers with these
new divisors, with the same value in every cohomological realization.
Here the relevant intersections are with products of divisors of
complementary codimension.

The key new input into the proof is provided by Kisin--Zhou's lifting
results for Hodge-type Shimura varieties \cite[Section~2.2]{KZ25b}.
They allow one to change a characteristic-zero lift, after moving
within the isogeny class of its reduction, while retaining prescribed
tensors.  We use both their CM lifting theorem and their construction
of lifts realizing an admissible Hodge filtration.  These results make
it possible to carry out the simultaneous-lifting strategy proposed
by Milne \cite[Question~10.6 and Proposition~10.7]{Mil08}.

Fix $\Qbar\subset\C$, a prime $p$, and a $p$-adic place $w$ of
$\Qbar$. Put
\[
 k=\overline{\mathbf F}_p,\qquad K_0=W(k)[1/p],
 \qquad C_w=\widehat{\overline{\mathbf Q}_p},
\]
with compatible embeddings. Good reduction is understood after
descent to a number field and finite extension at $w$. If $\gamma$
is a rational Hodge class, Deligne's absolute-Hodge theorem and the
Blasius--Wintenberger comparison theorem give its specialized
realizations $\gamma_{0,v}$, for $v=\ell\ne p$ and $v=p$
\cite{Del82,Bla94,Moo98}. In the crystalline realization we extend
coefficients from $K_0$ to $C_w$.

\begin{theorem}[Milne's rationality conjecture]
\label{thm:rationality}
Let $A/\Qbar$ be an abelian variety of dimension $d$ with good
reduction $A_0/k$, and let
\[
 \gamma\in H^{2r}(A(\C),\Q(r))
\]
be a rational Hodge class. For every rational Lefschetz class
$\delta$ of codimension $d-r$ on $A_0$, there is $q\in\Q$ such that
\[
 \Tr_v(\gamma_{0,v}\,\delta_v)=q
 \qquad(v=\ell\ne p\text{ or }v=p).
\]
Here a rational Lefschetz class is a rational polynomial in divisor
classes; $\Lef^r(A_0)$ denotes their space modulo numerical equivalence.
All traces have their cycle-class normalization.

Equivalently, there is a unique $\lambda_\gamma\in\Lef^r(A_0)$
such that, simultaneously in every realization,
\[
 \gamma_{0,v}=(\lambda_\gamma)_v+\gamma_{0,v}^{\perp},
 \qquad
 \gamma_{0,v}^{\perp}\perp\Lef^{d-r}(A_0).
\]
Thus the Lefschetz projections of the specialized Hodge class are
the realizations of one rational class.
\end{theorem}

The proof reduces to a more concrete assertion about Weil classes.
Let $Z/\Qbar$ have good reduction $Z_0$ and an action of a CM field $E$, with
$\rk_E H^1(Z,\Q)=2s$, balanced Hodge multiplicities $(s,s)$ at every
embedding, and a polarization inducing complex conjugation on $E$.
The associated space $W_E^s(Z)$ consists of the rational classes whose
components, after splitting $E$, lie in the determinant lines of its
eigenspaces; see Section~\ref{subsec:weil-classes}.  For
$\gamma\in W_E^s(Z)$, either
\[
 \Tr_v(\gamma_{0,v}\,\delta_v)=0
 \quad\text{for every complementary Lefschetz class and every }v,
\]
or there is a single $z\in\Lef^s(Z_0)$ whose realization is
$\gamma_{0,v}$ for every $v$.
Thus a nonzero Lefschetz pairing forces the specialized Weil class
itself to be a simultaneous rational Lefschetz class.
This proves a stronger form of the expected orthogonal decomposition
first for reductions of Weil classes: each such class lies entirely
in one of the two summands. The reductions through CM and Weil
classes then establish rationality for arbitrary Hodge classes,
and perfectness of the Lefschetz pairing gives their general
orthogonal decomposition.

The proof is organized by the reductions that lead to this dichotomy.
\begin{enumerate}
\item \emph{Pass to CM.} Kisin--Zhou's special-point lifting theorem,
with a tensor-preserving marking of the special fiber, expresses the
specialization of $\gamma$ as a rational pullback of a specialized
Hodge class on a CM abelian variety.
\item \emph{Pass to Weil classes.} The Deligne--Andr\'e--Milne
reduction expresses a CM Hodge class as a sum of rational pullbacks
of balanced Weil classes. The desired pairing property is preserved
by these pullbacks.
\item \emph{Extract an endomorphism.} Write $\theta$ for the polarization
class and $\dagger$ for its Rosati involution.  A nonzero Lefschetz pairing
produces an invertible $u\in\End^0(Z_0)$ satisfying
\[
 u^\dagger=u,\qquad ue=\bar e u\quad(e\in E),
 \qquad
 \Tr_v(\gamma_{0,v}D_u^s\theta^{\dim Z-2s})\ne0.
\]
Here $\bar e$ is CM conjugation and $D_u$ is the rational divisor
corresponding to the symmetric homomorphism obtained by composing the
polarization with $u$.
\item \emph{Lift simultaneously.} The common centralizer of $E$
and $u$ in the polarization similitude group has symplectic factors
with one common multiplier.  Its isocrystal satisfies the standard
nonemptiness criterion for a balanced weakly admissible Hodge filtration.
Kisin--Zhou's lifting construction realizes this filtration on an
abelian variety, retaining both the Weil class and $u$.
\item \emph{Use the Lefschetz pairing.} Over $\C$, the Weil-class
space is an irreducible, multiplicity-one representation of $E^\times$.
The rational projector onto the Lefschetz algebra therefore acts on
it as either zero or the identity. The preserved nonzero pairing
forces the latter. A rational divisor expression on the lift then
specializes in every realization.
\end{enumerate}

Section~\ref{sec:global} carries out the CM and Weil reductions.
Sections~\ref{sec:rw-weil} and~\ref{sec:simultaneous-lifting} construct
the endomorphism and a filtration preserving it; these are the
ingredients that allow the second application of Kisin--Zhou.
Section~\ref{sec:completion} proves the dichotomy and the theorem.
Appendix~\ref{app:transport} gives the precise lifting statements used
in both applications, including the quasi-isogenies that identify the
specialized tensors.

\subsection{Authorship}

Most of this document was produced by ChatGPT Astra 6 via questions and feedback from Keerthi Madapusi. Claude Opus 5.5 contributed part of the content of \S\ref{sec:simultaneous-lifting}. Markdown file with the entire ChatGPT log is available here: \url{https://keerthimadapusi.com/assets/ai-notes/milne-rationality/milne-rationality-chat.md}

\section{Reduction to balanced Weil classes}
\label{sec:global}

The two reductions in this section express a Hodge class as a sum of
pullbacks from other abelian varieties.  We first record that rationality
of its Lefschetz pairings is preserved by these operations.  Kisin--Zhou's
CM lifting theorem then reduces the problem to CM Hodge classes, and
the Deligne--Andr\'e--Milne construction reduces these to Weil classes.

\subsection{The rational Lefschetz algebra}

For an abelian variety $X/k$, write $\operatorname{Lef}^r(X)$ for the
rational span of products of $r$ divisor classes, modulo numerical
equivalence. Put $k_\ell=\Q_\ell$ for $\ell\ne p$ and $k_p=C_w$.
Its cycle maps are injective and identify
$\operatorname{Lef}^r(X)\otimes_\Q k_v$ with the divisor-generated
subspaces of the corresponding cohomology. The same statements hold
in rational Betti cohomology for a complex abelian variety.  The intersection pairing
\[
 \operatorname{Lef}^r(X)\times
 \operatorname{Lef}^{\dim X-r}(X)\longrightarrow\mathbf Q
\]
is perfect.  Pullback, pushforward, and the Lefschetz operators preserve
these subspaces \cite[Section~5]{Mil99}.  We call the realizations of a
single element of $\operatorname{Lef}^r(X)$ a
\emph{simultaneous rational Lefschetz class}.

We work with rational homomorphisms of abelian varieties.  If
$f\in\operatorname{Hom}^0(X,Y)$ and $Nf$ is an actual homomorphism, then
on cohomology of degree $2r$,
\begin{equation}\label{eq:rational-pullback}
 f^*=N^{-2r}(Nf)^*.
\end{equation}
This convention is the same in every realization.

\begin{definition}\label{def:pairing-property}
A tuple $\alpha=(\alpha_v)_v$ of classes of codimension $r$ on $X$
has the \emph{rational pairing property} if, for every
$\delta\in\operatorname{Lef}^{\dim X-r}(X)$, the values
$\operatorname{Tr}_v(\alpha_v\delta_v)$ are the images of a single
rational number.
\end{definition}

\begin{lemma}\label{lem:pullback}
The rational pairing property is preserved by rational linear
combinations and by pullback along rational homomorphisms.
\end{lemma}
\begin{proof}
Only pullback requires explanation.  First let $f:X\to Y$ be an actual
homomorphism.  If $\delta\in\operatorname{Lef}^{\dim X-r}(X)$, then
$f_*\delta_v$ belongs to the complementary Lefschetz subspace of $Y$
in every realization.  Its coordinates in a rational basis are rational
and independent of $v$: pairing with a rational dual basis computes
them as the intersection numbers
$\deg(\delta\, f^*\epsilon)$ on $X$.
Thus $f_*\delta$ is one simultaneous rational Lefschetz class.
The projection formula proves the assertion for $f^*\alpha$.
Equation~\eqref{eq:rational-pullback} gives the assertion for rational
$f$; degrees outside the cohomological range are zero.
\end{proof}

\begin{proposition}[Rationality and the orthogonal decomposition]
\label{prop:rational-projection}
Let $\alpha=(\alpha_v)_v$ be a tuple of classes of codimension $r$
on an abelian variety $X$ of dimension $d$. It has the rational
pairing property if and only if there is a unique
$\lambda\in\Lef^r(X)$ such that
\[
 \alpha_v=\lambda_v+\alpha_v^\perp,
 \qquad
 \Tr_v(\alpha_v^\perp\delta_v)=0
 \quad\text{for all }\delta\in\Lef^{d-r}(X)
\]
in every realization. In this sense the decomposition into a
Lefschetz part and an orthogonal part is defined over $\Q$ and
independent of the realization.
\end{proposition}
\begin{proof}
Perfectness identifies $\Lef^r(X)$ with the rational dual of
$\Lef^{d-r}(X)$. If $\alpha$ has the pairing property, its common
rational functional on the latter space is represented by a unique
$\lambda\in\Lef^r(X)$. Subtracting $\lambda_v$ gives the asserted
orthogonal remainder. Conversely such a decomposition computes
every pairing as the rational intersection number $\deg(\lambda\delta)$.
\end{proof}

The projection is a formal consequence of rationality. The proof
below first obtains its stronger, pure form for specialized Weil
classes: either their projection is zero, or it is the class itself.
Rational pullback preserves the pairing property, although it need
not preserve this pure alternative. This is why the final theorem
asserts a decomposition for general Hodge classes.

\subsection{Transport to a CM point}

Kisin--Zhou's CM lifting theorem lets us replace the original
characteristic-zero lift while retaining its Hodge tensors on the
special fiber.  We use it in the following form, allowing a power
of the original abelian variety.

\begin{proposition}[CM transport]\label{prop:cm-transport}
Let $A/\overline{\mathbf Q}$ have positive dimension and good reduction
$A_0$, and let $\gamma$ be a rational Hodge class on $A$.  There are
a positive integer $n$, a CM abelian variety $C/\overline{\mathbf Q}$
with good reduction, a quasi-isogeny $a:A_0^n\to C_0$, and a rational
Hodge class $\kappa$ on $C$ such that
\[
 (a\circ j)^*\kappa_{0,v}=\gamma_{0,v}\qquad\text{for every }v,
\]
where $j:A_0\to A_0^n$ includes the first factor.
\end{proposition}
\begin{proof}
Use the Mumford--Tate Shimura datum of $A$ and apply the CM alternative
of Proposition~\ref{prop:transport}.  The Hodge class is a tensor of
that datum, with its Tate twist.  The tensor-preserving quasi-isogeny
gives the required equality in every realization.
\end{proof}

The power $A^n$ allows the auxiliary Shimura construction in
Appendix~\ref{app:transport}; restriction to its first factor recovers
the class on $A_0$.

\subsection{Balanced Weil classes}
\label{subsec:weil-classes}

Let $A/\mathbf C$ be a polarized abelian variety of dimension $g$, with an action of a
CM field $E$ such that Rosati induces complex conjugation on $E$.  Suppose
$V=H_1(A,\mathbf Q)$ has rank $2s$ over $E$, where $s\geq1$.
Thus $g=s[E:\mathbf Q]\geq2s$.  Over a splitting field $\Omega$ of $E$,
write $V_\tau$ for the eigenspace belonging to an embedding
$\tau:E\hookrightarrow\Omega$.  The Weil space is
\[
 W_E^s(A)_\Omega
 =\bigoplus_{\tau:E\hookrightarrow\Omega}
   \bigwedge^{2s}V_\tau^*(s)
 \subset H^{2s}(A,\Omega(s)).
\]
Each summand is extended by zero on the other eigenspaces.  We say
that $A$ is of \emph{balanced Weil type} if its Hodge signatures are
$(s,s)$ at every embedding.  In this case $W_E^s(A)$ consists of
rational Hodge classes.

\subsection{From CM Hodge classes to Weil classes}

We use the Deligne--Andr\'e reduction in the following form; compare
\cite{And92} and \cite[Theorem~1]{Mil20}.  A short account of the
construction records why good reduction is preserved.

\begin{proposition}\label{prop:cm-weil}
Let $C/\overline{\mathbf Q}$ be of CM type, with good reduction at the
chosen place.  Every rational Hodge class $\kappa$ of positive
codimension $r$ can be written
\[
 \kappa=\sum_i f_i^*\eta_i,
\]
where $f_i\in\operatorname{Hom}^0(C,Z_i)$ and $\eta_i$ is a rational
Weil class on $Z_i$.  Each $Z_i$ has good reduction and an action of a
CM field $E_i$ for which $H_1(Z_i,\mathbf Q)$ has rank $2r$, all Hodge
signatures are $(r,r)$, and some polarization induces conjugation on
$E_i$.  The equality specializes in every realization.
\end{proposition}
\begin{proof}
Choose a CM algebra $E'$ acting on $C$ such that
$V=H_1(C,\mathbf Q)$ is free of rank one over $E'$, and choose a finite
Galois CM field $F$ splitting $E'$.  Write
$V\otimes F=\bigoplus_{\rho\in S}V_\rho$, where
$S=\operatorname{Hom}_{\mathbf Q\text{-alg}}(E',F)$ and each
$V_\rho$ is a line.  The components of $\bigwedge^{2r}V^*$ are indexed
by subsets $\Delta\subset S$ of size $2r$.
If a rational Hodge class has a nonzero component at $\Delta$, then
every Galois conjugate of $\Delta$ contains exactly $r$ lines of each
Hodge type.

In the isogeny category form $C\otimes_{\mathbf Q}F$, a power of $C$
with the regular $F$-action.  The algebra
$E'\otimes_{\mathbf Q}F=\prod_{\rho\in S}F$ acts on this power.
Let $e_\Delta$ be the idempotent supported on $\Delta$ and let
$Z_\Delta$ be its image.  At an embedding $\tau:F\hookrightarrow
\overline{\mathbf Q}$, the $F$-eigenspace of $H_1(Z_\Delta)$ is
\[
 \bigoplus_{\rho\in\Delta}V_{\tau\rho}.
\]
It therefore has dimension $2r$ and signature $(r,r)$.
Tensor a polarization on $C$ with the positive rational form
$(a,b)\mapsto\operatorname{Tr}_{F/\mathbf Q}(a\bar b)$ and restrict
to $Z_\Delta$.  The resulting polarization induces conjugation on $F$.

The map $v\mapsto e_\Delta(v\otimes1)$ comes from a rational
homomorphism $f_\Delta:C\to Z_\Delta$.  Pullback of the determinant
line at the identity embedding of $F$ is the component indexed by
$\Delta$; the other embeddings give its conjugate components.
Consequently the rational subspaces
$f_\Delta^*W_F^r(Z_\Delta)$ span the rational Hodge classes under
consideration.  The spanning assertion descends from $F$ to
$\mathbf Q$, since it is an inclusion of rational vector spaces.

All the $Z_\Delta$ are factors, up to isogeny, of powers of $C$.
After descending the finitely many maps to a common number field and
extending the chosen place, these factors have good reduction by the
N\'eron--Ogg--Shafarevich criterion.  The rational homomorphisms
specialize after clearing denominators.  The comparison theorems and
functoriality then specialize the displayed equality with its original
rational coefficients.
\end{proof}

\section{Weil classes and nonzero Lefschetz pairings}
\label{sec:rw-weil}

We first explain what a simultaneous lift of a Weil class and a divisor
would achieve.  In characteristic zero, a Weil class with a nonzero
Lefschetz pairing already belongs to the divisor algebra.  We then
show that a nonzero pairing on the special fiber can be detected by
a divisor associated with an invertible, conjugate-linear endomorphism.
Section~\ref{sec:simultaneous-lifting} will lift this endomorphism
together with the Weil class.

\subsection{A characteristic-zero observation}

\begin{lemma}[Weil classes and the Lefschetz projector]
\label{lem:rw-weil-projector}
Let $A/\mathbf C$ have an $E$-action of rank $2s$ as above.  Then precisely
one of the following holds:
\[
 W_E^s(A)\subset\operatorname{Lef}^s(A),
 \qquad\text{or}\qquad
 W_E^s(A)\perp\operatorname{Lef}^{g-s}(A).
\]
In particular, a rational Weil class which has nonzero pairing with a
complementary Lefschetz class is itself Lefschetz.
\end{lemma}

\begin{proof}
The perfect intersection pairing on the rational Lefschetz algebra defines
a rational projection
\[
 P:H^{2s}(A,\mathbf Q(s))\longrightarrow\operatorname{Lef}^s(A),
 \qquad
 \langle P\alpha,\lambda\rangle=\langle\alpha,\lambda\rangle
 \quad(\lambda\in\operatorname{Lef}^{g-s}(A)).
\]
Its kernel is the orthogonal complement of
$\operatorname{Lef}^{g-s}(A)$.  Both its image and kernel are stable under
$e^*$ for $e\in E^\times$: the Lefschetz algebra is stable under rational
endomorphisms, and the adjoint of $e^*$ is
$\deg(e)(e^{-1})^*$.  Thus $P$ is $E^\times$-equivariant, and hence
equivariant for the rational torus $\operatorname{Res}_{E/\mathbf Q}\mathbf G_m$.

The weights of the Weil space are $\tau^{2s}$, one for each embedding of
$E$.  Each occurs with multiplicity one in all of $H^{2s}(A,\mathbf Q(s))$:
the corresponding weight space is exactly
$\bigwedge^{2s}V_\tau^*(s)$.  Consequently $P$ preserves the Weil space.
These weights form a single Galois orbit, so the Weil space is an
irreducible rational representation of this torus.  The restriction of the
idempotent $P$ is therefore either zero or the identity.  This gives the two
alternatives.
\end{proof}

\subsection{Finding the endomorphism that must lift}
\label{subsec:detect-u}

Let $A_0/\overline{\mathbf F}_p$ be the good reduction of a balanced Weil
variety $A$, and put $g=\dim A$.  Write $\theta$ for its polarization
class and $\dagger$ for Rosati.  For the eigenspace calculations below,
fix one cohomological realization and let $V$ be its degree-one
homology, the dual of $H^1$.  After splitting $E$, write $V_\xi$ for
its $\xi$-eigenspace and $\psi$ for the polarization form on $V$.  Set
\[
 U=\{u\in\operatorname{End}^0(A_0):
       u^\dagger=u,\quad ue=\bar e u\text{ for all }e\in E\}.
\]
For $t^\dagger=t$, let $D_t$ be the rational divisor whose alternating form
is $\psi(x,ty)$.

\begin{lemma}[Detection by an invertible endomorphism]
\label{lem:rw-detect-u}
Fix any of the cohomological realizations, allowing the coefficient
extension used for crystalline specialization.  Suppose a specialized Weil
class $\gamma_0$ has nonzero pairing with a complementary Lefschetz class.
Then there is an invertible $u\in U$ such that
\[
 \operatorname{Tr}\bigl(\gamma_0 D_u^s\theta^{g-2s}\bigr)\ne0.
\]
\end{lemma}

\begin{proof}
Hard Lefschetz on the divisor algebra gives
\[
 \operatorname{Lef}^{g-s}(A_0)
 =\theta^{g-2s}\operatorname{Lef}^s(A_0).
\]
The polarization identity expresses products of $s$ rational divisor
classes as rational linear combinations of powers $D^s$.
Hence there is a rational divisor $D_t$ with
$\operatorname{Tr}(\gamma_0D_t^s\theta^{g-2s})\ne0$.

After splitting $E$, let $p_\xi$ be its eigenspace projectors.  The operation
\[
 \Pi(t)=\sum_\xi p_{\bar\xi}t p_\xi
\]
is Galois invariant, so defines a rational linear map on
$\operatorname{End}^0(A_0)$.  Since $p_\xi^\dagger=p_{\bar\xi}$, it maps
Rosati-fixed endomorphisms to $U$.  For $x,y\in V_\xi$ one has
\[
 \psi(x,\Pi(t)y)=\psi(x,ty).
\]
Replacing $D_t$ by $D_{\Pi(t)}$ preserves the whole pairing.
Indeed, a pure component of $\gamma_0$ fills $V_\tau$ in degree $2s$.
Polarization factors cannot then use $V_\tau$ or $V_{\bar\tau}$, because
$\psi$ pairs those two spaces.  All $2s$ degrees on $V_{\bar\tau}$ must
come from the $s$ divisor factors; each factor therefore contributes exactly
its restriction to that eigenspace.  Those restrictions are unchanged by
$\Pi$.

Thus $u=\Pi(t)\in U$ satisfies
$\operatorname{Tr}(\gamma_0D_u^s\theta^{g-2s})\ne0$.
At least one pure component contributes nontrivially.  For its conjugate
embedding $\bar\tau$, this forces $D_u^s|_{V_{\bar\tau}}\ne0$, so
$\psi(x,uy)|_{V_{\bar\tau}}$ is nondegenerate.

It remains to propagate invertibility from this eigenspace to all of them.
Rosati positivity makes $u$ semisimple \cite[Theorem~17.3]{Mil86}, so
$\ker(u^2)=\ker(u)$.  Thus $v=u^2$, which commutes with $E$, is invertible
on $V_{\bar\tau}$.  Its $E$-characteristic polynomial belongs to $E[T]$.
Indeed, the rationality of the ordinary characteristic polynomial of every
rational endomorphism makes
$e\mapsto\operatorname{Tr}(ev^n)$ a rational linear functional on $E$.
The trace pairing expresses it uniquely as
$e\mapsto\operatorname{Tr}_{E/\mathbf Q}(ea_n)$ for some $a_n\in E$.
After splitting $E$, this says
$\operatorname{Tr}(v_\xi^n)=\xi(a_n)$; Newton identities give the asserted
characteristic polynomial.  Its constant term has nonzero
$\bar\tau$-image and is therefore nonzero in $E$, and under every
embedding.  Hence $v$, and consequently $u$, is invertible.
\end{proof}

The characteristic-polynomial rationality used here includes crystalline
cohomology: for an integral endomorphism $a$,
$\det(n-a\mid H^1)=\deg([n]-a)$ for all but finitely many integers $n$.
Interpolation gives the same rational polynomial in every realization;
clearing denominators treats rational endomorphisms
\cite[Appendix, Proposition~A.2]{Mil99}.


\section{Simultaneous lifting through a reductive subgroup}
\label{sec:simultaneous-lifting}

We now lift the Weil class together with the endomorphism $u$ found
in Lemma~\ref{lem:rw-detect-u}.  The local task is to choose a balanced
Hodge filtration preserving $E$ and $u$.  Their centralizer has
symplectic derived factors and one similitude character, so the
standard nonemptiness criterion supplies this filtration.  Kisin--Zhou's
lifting argument then realizes it on an abelian variety up to isogeny.
Write $\sigma$ for the Frobenius of $K_0$.

\subsection{The general lifting principle}

For a connected reductive group $H/\mathbf Q_p$, write $B(H)$ for its
set of isocrystal classes.  A geometric conjugacy class $\{\mu_H\}$ of
cocharacters defines the subset
\[
 B(H,\{\mu_H\})=
 \bigl\{[b_H]:\ \kappa_H(b_H)=\mu_H^\natural,
                  \quad \nu_{b_H}\preceq\mu_H^\diamond\bigr\}.
\]
Here $\Gamma=\Gal(\overline{\mathbf Q}_p/\mathbf Q_p)$,
$\kappa_H(b_H)$ is the Kottwitz invariant in the coinvariants
$\pi_1(H)_\Gamma$ of the algebraic fundamental group, and
$\mu_H^\natural$ is the image of $\mu_H$ in this group.
The dominant Newton point is $\nu_{b_H}$, and $\mu_H^\diamond$ is the
Galois average of the dominant representative of $\{\mu_H\}$.
We say that a filtered isocrystal with tensors has \emph{finite
local-field descent} if it comes by scalar extension from such data
over $L_0\subset L$, where $L/\mathbf Q_p$ is finite and $L_0$ is its
maximal unramified subfield.

\begin{proposition}[Lifting additional tensors]
\label{prop:reductive-lifting}
Let $H\hookrightarrow G$ be connected reductive groups over
$\mathbf Q_p$.  Suppose a $G$-isocrystal represented by $[b]\in B(G)$
has a specified reduction to $[b_H]\in B(H)$.  Let $\{\mu_H\}$ map to
the desired $G$-conjugacy class $\{\mu\}$, and assume
\[
                   [b_H]\in B(H,\{\mu_H\}).
\]
Over a finite extension of $K_0$ there is a weakly admissible filtered
isocrystal with $H$-structure, underlying isocrystal $b_H$, and Hodge
type $\{\mu_H\}$.  Extending its structure group gives a filtered lift
of $b$ of type $\{\mu\}$.

If the isocrystal and tensor data descend to a finite unramified
extension of $\mathbf Q_p$, the filtration can be chosen with finite
local-field descent.  The resulting filtered isocrystal is then
admissible.
\end{proposition}

\begin{proof}
The weakly admissible period domain
\[
                  \mathcal F(H,b_H,\{\mu_H\})^{\mathrm{wa}}
\]
is nonempty by \cite[Theorem~9.5.10]{DOR10}, or
\cite[Proposition~3.1]{RV14}.  A classical point is defined over a finite
extension of $K_0$ and gives the required filtration.  If the tensors
have finite descent, the constrained flag variety is defined over a
finite extension of $\mathbf Q_p$.  Its
$\overline{\mathbf Q}_p$-points are dense in its $C_w$-points.
Since the weakly admissible locus is open, such a point can
be chosen in the weakly admissible locus.  It is defined over a finite
extension $L/\mathbf Q_p$.  Weak admissibility restricts to the
descended Frobenius subobjects over $L_0$, and
\cite[Theorem~A]{CF00} makes the descended filtered isocrystal
admissible.  Scalar extension gives the assertion over $K_0L$.
\end{proof}

Tensors fixed by $H$ become filtered morphisms, so endomorphisms
defining $H$ preserve the resulting filtration.  We next identify
the centralizer of $E$ and $u$ and check this nonemptiness criterion
for its isocrystal.

\subsection{The symplectic centralizer}

We apply Proposition~\ref{prop:reductive-lifting} to the centralizer
of the endomorphisms we want to lift.  Let
$A_0/\overline{\mathbf F}_p$ have an action of a CM field $E$ and a
polarization whose Rosati involution induces complex conjugation on
$E$.  Put
\[
 D=H^1_{\mathrm{cris}}(A_0/W(\overline{\mathbf F}_p))[1/p],
 \qquad \operatorname{rank}_{E\otimes K_0}D=2s.
\]
Write $\beta$ for the pairing on $D$ dual to the homological
polarization, with values in the
isocrystal line of slope one.  Suppose that $u\in\operatorname{End}^0(A_0)$
is invertible and satisfies
\begin{equation}
\label{eq:u-conditions}
                 u^\dagger=u,\qquad ue=\bar e u\quad(e\in E).
\end{equation}
All these data descend to a finite field.

\begin{lemma}[The centralizer of $E$ and $u$]
\label{lem:symplectic-centralizer}
There is a $\mathbf Q_p$-space $(V_p,\psi_p)$ with $E\otimes\mathbf Q_p$
and $u$ actions whose scalar extension to $K_0$ is isomorphic to
$(D,\beta,E,u)$ after forgetting Frobenius and trivializing the
pairing line.  For
\[
 H=Z_{\operatorname{GSp}_E(V_p,\psi_p)}(u),
\]
the group $H$ is connected reductive.  For suitable positive integers
$m_a$, its geometric form is
\begin{equation}
\label{eq:common-symplectic-centralizer}
 H_{\overline{\mathbf Q}_p}\simeq
 \left\{(g_a)\in\prod_a\operatorname{GSp}_{2m_a}:
                  c(g_a)\text{ is independent of }a\right\}.
\end{equation}
In particular,
\[
 H^{\mathrm{der}}_{\overline{\mathbf Q}_p}
       \simeq\prod_a\operatorname{Sp}_{2m_a},\qquad
 H^{\mathrm{ab}}\simeq\mathbf G_m,\qquad
 \pi_1(H)_\Gamma\simeq\mathbf Z,
\]
with the last two identifications induced by the common multiplier.
\end{lemma}

\begin{proof}
Positivity of Rosati makes left multiplication by $u$ self-adjoint
for a positive definite trace pairing on
$\operatorname{End}^0(A_0)\otimes\mathbf R$
\cite[Theorem~17.3]{Mil86}; hence $u$ and $u^2$ are semisimple.
Over an algebraic closure, decompose $D$ simultaneously by the
$E$-embeddings and the eigenvalues of $u^2$:
\[
                         D=\bigoplus_{\tau,z}M_{\tau,z}.
\]
The operator $u$ identifies $M_{\tau,z}$ with $M_{\bar\tau,z}$.
On $M_{\tau,z}$ the form
\[
                         B_{\tau,z}(x,y)=\beta(x,uy)
\]
is alternating and nondegenerate.  Thus $\dim M_{\tau,z}=2m_{\tau,z}$.
An automorphism commuting with $E,u$ is determined by its action on
one member of each conjugate pair; preserving $\beta$ up to one scalar
is exactly the common-similitude condition for these symplectic forms.
This proves the geometric group description.

The $\mathbf Q_p$-model is standard linear algebra for the algebraic
endomorphism algebra $S=\mathbf Q[E,u]$ with its Rosati involution.
Its factors are quaternion algebras with orthogonal involution over
the factors of $\mathbf Q[E^+,u^2]$, where $E^+$ is the maximal
totally real subfield of $E$.  The rational
character of its cohomological realization and the even symplectic
multiplicities above give the required alternating
$S\otimes\mathbf Q_p$-module, by the usual description of modules
over algebras with involution.  Since the data have finite descent,
the identification over $K_0$ may also be chosen with finite descent.

Finally the kernel of the common multiplier in
\eqref{eq:common-symplectic-centralizer} is a product of simply
connected symplectic groups.  It is the derived group, and the
multiplier identifies the abelianization with $\mathbf G_m$.
\end{proof}

\begin{theorem}[A filtration preserving $E$ and $u$]
\label{thm:balanced-filtration}
Under \eqref{eq:u-conditions}, there is a finite extension $K/K_0$
and a weakly admissible filtration on $D\otimes_{K_0}K$, with finite
local-field descent, such that its subspace $L=\operatorname{Fil}^1$
is $E$- and $u$-stable, is Lagrangian for
$\beta$, and satisfies
\[
                             \dim L_\tau=s
\]
at every embedding of $E$, after extending scalars to split $E$.
\end{theorem}

\begin{proof}
Choose the $\mathbf Q_p$-model of Lemma~\ref{lem:symplectic-centralizer}
and write Frobenius as $b\sigma$.  It commutes with $E,u$ and scales
the pairing by $p$, so $b\in H(K_0)$ and $c(b)=p$.

Let $\{\mu_H\}$ be the class which is Siegel on each factor in
\eqref{eq:common-symplectic-centralizer}: its weights are
$1^{m_a},0^{m_a}$ and its common multiplier is $t$.  This geometric
class is Galois invariant.  The multiplier detects its entire
Kottwitz invariant, and hence
\[
                       \kappa_H(b)=1=\mu_H^\natural.
\]
Every slope of $D$ lies in $[0,1]$.  On each symplectic factor the
Newton weights have the form
\[
 a_1,\ldots,a_m,1-a_m,\ldots,1-a_1,
               \qquad 1\geq a_1\geq\cdots\geq a_m\geq\tfrac12.
\]
Thus $\sum_{i=1}^j a_i\leq j$ for $1\leq j\leq m$, which is exactly
the dominance inequality below the Siegel cocharacter in type $C_m$.
Consequently
\[
                 \nu_b\preceq\mu_H^\diamond=\mu_H,
                 \qquad [b]\in B(H,\{\mu_H\}).
\]
Proposition~\ref{prop:reductive-lifting} now supplies the filtration.
Its defining cocharacter commutes with $E,u$, and the weight-one
space is Lagrangian.  Since $\sum_zm_{\tau,z}=s$, it has dimension
$s$ in each $E$-eigenspace.

Finally, a symplectic similitude on $M_{\tau,z}$ has determinant
$c^{m_{\tau,z}}$.  Therefore every element of $H$ satisfies
\begin{equation}
\label{eq:centralizer-weil-det}
                              \det_E(g)=c(g)^s.
\end{equation}
Thus the cocharacter fixes the Tate-twisted Weil tensors and has
the balanced multiplicities required for a lift of Weil type.
\end{proof}

\subsection{From the filtration to a marked abelian lift}

We now use Kisin--Zhou to realize the filtration on an abelian
variety, while preserving the Weil class and the endomorphism.
The quasi-isogeny in the following statement specifies how their
specializations are identified with the original data.

\begin{corollary}[Simultaneous lifting of the Weil class and the divisor]
\label{cor:joint-lift}
Let $A/\overline{\mathbf Q}$ be a polarized abelian variety of balanced
Weil type for $E$, with good reduction $A_0$.  Suppose an invertible
$u\in\operatorname{End}^0(A_0)$ satisfies
\eqref{eq:u-conditions}.  For every rational Weil class
$\gamma\in W_E^s(A)$, there exist an abelian variety $C$ over a local
characteristic-zero field, a quasi-isogeny
$f_0:A_0\longrightarrow C_0$, and a rational Weil class
$\widetilde\gamma\in W_E^s(C)$ such that:
\begin{enumerate}
 \item the $E$-action, the transported polarization, and
       $f_0uf_0^{-1}$ lift to $C$;
 \item $f_0^*\widetilde\gamma_0=\gamma_0$ simultaneously in all the
       realizations under consideration;
 \item the rational divisor $D_u$ lifts through $f_0$ to a rational
       divisor $\widetilde D_u$ on $C$.
\end{enumerate}
Hodge classes on $C$ are interpreted through a complex embedding;
their indicated specializations are supplied by the canonical tensors
of the Shimura construction.
\end{corollary}

\begin{proof}
To retain the Weil class, we use the following group on rational
Betti homology:
\[
 G_W=\{g\in\operatorname{GSp}_E(H_1(A),\psi):
                              \det_E(g)=c(g)^s\}.
\]
Here $\psi$ is the polarization form and $c$ its similitude character.
The filtration orbit determined by $A$ consists of the $E$-stable
Lagrangians having dimension $s$ in every eigenspace.  The kernel of
the multiplier in $G_W$ is geometrically
a product of $\operatorname{SL}_{2s}$, and its real adjoint factors
have signature $(s,s)$; hence the given Hodge homomorphism defines a
Shimura datum of Hodge type.  Each rational Weil class, with its Tate
twist, is a $G_W$-invariant tensor.

Theorem~\ref{thm:balanced-filtration} gives an admissible filtration
in this orbit.  Apply the prescribed-filtration alternative of
Proposition~\ref{prop:transport}.  We obtain $B$, a quasi-isogeny
$a:A_0^n\to B_0$, and a rational Hodge class $\kappa$ with
\[
 (aj)^*\kappa_0=\gamma_0,\qquad
 a^*\operatorname{Fil}^1H^1_{\mathrm{dR}}(B)=L^{\oplus n},
\]
where $j$ includes the first factor.

Let $\operatorname{pr}_1:A_0^n\to A_0$ be the first projection.
The rational projector $R_0=aj\operatorname{pr}_1a^{-1}$ cuts out
the first factor through the marking.  The operators acting by $E$
and $u$ on this factor and by zero on the others also transport
to rational endomorphisms of $B_0$.  They all preserve the filtration
and therefore lift
uniquely to rational endomorphisms of $B$, by the usual
Grothendieck--Messing lifting criterion.\footnote{In the isogeny
category, use Drinfeld's lifting modulo $p^2$
\cite[Lemma~1.1.3]{Kat81}, followed by Grothendieck--Messing and
formal existence; see \cite[Section~4.2]{Ill15}.}
Uniqueness preserves their algebraic relations.  Let $C$ be the image
of the lifted projector, in the
isogeny category.  The marking $aj$ identifies $A_0$ with $C_0$ up to
isogeny and gives $f_0$.  Restrict $\kappa$ to $C$ to obtain
$\widetilde\gamma$.  Its specializations are those of $\gamma$ under
this marking.  It is a Weil class: the determinant summand is defined
functorially from the $E$-action, and this condition can be checked in
crystalline cohomology and carried back through comparison.

The polarization homomorphism is filtered because $L$ is Lagrangian,
and $u$ is filtered because $uL=L$.  The polarization therefore lifts;
its rational divisor class is ample since its specialization is ample.
Their composite, the symmetric homomorphism defining $D_u$, also
satisfies the lifting criterion and yields $\widetilde D_u$.  This
proves all assertions with the required marking.
\end{proof}

\section{The Weil dichotomy and the main theorem}
\label{sec:completion}

The simultaneous lift of Section~\ref{sec:simultaneous-lifting}
allows us to apply the characteristic-zero Lefschetz projector to a
specialized Weil class with nonzero pairing.  This gives the dichotomy
from which the rationality theorem follows.

\begin{theorem}[The specialized Weil dichotomy]
\label{thm:weil-dichotomy}
Let $\gamma$ be a rational Weil class on a balanced Weil variety $A/\Qbar$ with
good reduction $A_0$.  Either all complementary Lefschetz pairings of
$\gamma_0$ vanish in every realization, or $\gamma_0$ is a simultaneous
rational Lefschetz class.
\end{theorem}

\begin{proof}
Put $g=\dim A$ and let $\theta$ be the specialized polarization.
If some pairing is nonzero in some realization, choose $u$ by
Lemma~\ref{lem:rw-detect-u}.  Apply Corollary~\ref{cor:joint-lift} to
$\gamma$, $E$, $u$, and the polarization.  It supplies, up to isogeny, an
abelian lift $B$ with a rational Weil class $\eta$ and rational divisors
$D,\Theta$ whose specializations pull back to
$\gamma_0,D_u,\theta$, respectively, under the specified special-fiber
marking.  All these compatibilities hold simultaneously in the realizations
under consideration.

Choose a complex realization of $B$.  Compatibility with the chosen
nonzero specialized pairing gives
\[
 \operatorname{Tr}(\eta D^s\Theta^{g-2s})\ne0.
\]
Lemma~\ref{lem:rw-weil-projector} implies that $\eta$ is a rational
Lefschetz class.  Write it as a rational polynomial in divisor classes on
$B$.  The same identity specializes in every realization, because its
terms are absolute Hodge classes.  Pulling back by the special-fiber
marking expresses $\gamma_0$ as one rational polynomial in divisors on
$A_0$, simultaneously in all realizations.
\end{proof}

For these specialized Weil classes, the rational Lefschetz projection
of Proposition~\ref{prop:rational-projection} is thus either zero or
the class itself.

\begin{remark}[The uniform form]
The dichotomy can also be stated uniformly for the entire Weil space,
using the endomorphism space $U$ defined in Section~\ref{subsec:detect-u}.
If $U$ has no invertible element, Lemma~\ref{lem:rw-detect-u} makes every
pairing vanish. If $U$ has an invertible element, fix any rational Weil
class and apply Corollary~\ref{cor:joint-lift} using this element.
Its divisor on the lift is nondegenerate on every
$E$-eigenspace, so $D^s\Theta^{g-2s}$ has nonzero pairing with at least one
determinant line.  It therefore pairs nontrivially with the rational Weil
space.  Lemma~\ref{lem:rw-weil-projector} puts that entire space in the
Lefschetz algebra.  Transport and specialization give the uniform second
alternative for the original specialized Weil classes.
\end{remark}

\subsection{Deduction of the rationality theorem}

\begin{proof}[Proof of Theorem~\ref{thm:rationality}]
Classes of codimension zero or top codimension have the assertion by
the cycle normalization of the trace.  In the other degrees, apply the
CM transport theorem, Proposition~\ref{prop:cm-transport}, to obtain
a CM abelian variety $C/\overline{\mathbf Q}$, a rational Hodge class
$\kappa$ on $C$, and a rational homomorphism of special fibers
$f_0:A_0\to C_0$ such that
\[
 \gamma_{0,v}=f_0^*\kappa_{0,v}
 \qquad\text{for every }v.
\]
Proposition~\ref{prop:cm-weil} expresses $\kappa$ as a sum of rational
pullbacks of balanced Weil classes.  For each such class, the
dichotomy of Theorem~\ref{thm:weil-dichotomy} gives the rational pairing
property: in the orthogonal branch every value is zero; in the other
branch every value is the degree of one rational divisor intersection.
Lemma~\ref{lem:pullback} preserves this property through both reductions
and proves the pairing assertion. Proposition~\ref{prop:rational-projection}
then gives the unique common rational Lefschetz projection and the
orthogonal decomposition asserted in Theorem~\ref{thm:rationality}.
\end{proof}

\section{Consequences for specialization}
\label{sec:consequences}

\subsection{A theory of rational Tate classes}

Milne's theory of rational Tate classes asks for rational structures
on Tate cohomology that are compatible across realizations and with
the usual cycle operations.  The rationality theorem supplies such
a structure containing the reductions of Hodge classes.

Let $\mathcal S_0$ be the class of $k$-varieties whose connected
components are products of abelian varieties and projective spaces.
By \cite[Theorem~4.5]{Mil09}, the CM case of
Theorem~\ref{thm:rationality} gives a good theory $\mathcal R$ of
rational Tate classes on $\mathcal S_0$.  Its
realization maps are injective, it is stable under pullback, and it
contains the specializations of rational Hodge classes on CM abelian
varieties.  The same specialization property holds without the CM
hypothesis.

\begin{corollary}\label{cor:rational-tate}
For every $A/\overline{\mathbf Q}$ with good reduction $A_0$ and every
rational Hodge class $\gamma$ of codimension $r$, there is a unique
$\rho_\gamma\in\mathcal R^r(A_0)$ such that
\[
 (\rho_\gamma)_\ell=\gamma_{0,\ell}\quad(\ell\ne p),
 \qquad (\rho_\gamma)_p\otimes1=\gamma_{0,p}.
\]
\end{corollary}
\begin{proof}
For the unit and top-degree classes use their rational algebraic
representatives.  Otherwise CM transport gives
$\gamma_0=f_0^*\kappa_0$ with $\kappa$ a CM Hodge class.
The goodness axiom supplies $\rho_\kappa\in\mathcal R^r(C_0)$.
Choose $N>0$ with $Nf_0$ an actual homomorphism and set
\[
 \rho_\gamma=N^{-2r}(Nf_0)^*\rho_\kappa.
\]
Functoriality gives all the required components; injectivity of any one
realization gives uniqueness.
\end{proof}

\subsection{Algebraic specialization under the CM Hodge conjecture}

\begin{corollary}\label{cor:conditional-algebraicity}
Assume that every rational Hodge class on a CM abelian variety is
algebraic.  Under the hypotheses of Theorem~\ref{thm:rationality}, there
is a single $z_\gamma\in\operatorname{CH}^r(A_0)_{\mathbf Q}$ such that
\[
 \operatorname{cl}_\ell(z_\gamma)=\gamma_{0,\ell}\quad(\ell\ne p),
 \qquad\operatorname{cl}_{\mathrm{cris}}(z_\gamma)\otimes1
       =\gamma_{0,p}.
\]
For every complementary rational algebraic cycle $y$, all the
corresponding traces equal $\deg(z_\gamma\cdot y)\in\mathbf Q$.
\end{corollary}
\begin{proof}
Use CM transport to write $\gamma_0=f_0^*\kappa_0$.
By the assumed CM Hodge conjecture, $\kappa$ is represented by a
rational cycle $Z$ on $C$.  The representative can be taken over
$\overline{\mathbf Q}$: a complex representative spreads in a Hilbert
scheme of $C$, and specialization to an algebraic point on the same
connected component preserves its Betti class.  Specializing at the
chosen place gives one cycle $Z_0$ whose realizations are $\kappa_0$.
If $h=Nf_0$ is an actual homomorphism, then
\[
 z_\gamma=N^{-2r}h^*Z_0
\]
has the required realizations.  Here we use the usual Chow pullback
for a map between smooth varieties.  Compatibility with intersection
and trace gives the last assertion.
\end{proof}

\appendix
\section{The two applications of Kisin--Zhou}
\label{app:transport}

The proof uses Kisin--Zhou's results in two ways: to pass to a CM lift
in Section~\ref{sec:global}, and to realize a chosen admissible Hodge
filtration in Section~\ref{sec:simultaneous-lifting}.  In each case
we need a quasi-isogeny identifying the specialization of the original
Hodge class with that of the lifted class.  The following proposition
records both conclusions.

\begin{proposition}[Marked transport]
\label{prop:transport}
Let $A/\Qbar$ be a positive-dimensional polarized abelian variety with
good reduction $A_0$.  Put $V=H_1(A(\C),\Q)$ and write $\psi$ for
its polarization form.  Suppose
$(G,X)\hookrightarrow(\GSp(V,\psi),X_{\mathrm{Siegel}})$ is a
Hodge embedding containing the Hodge point of $A$.  Let
$\gamma\in H^{2r}(A(\C),\Q(r))$ be a rational $G$-invariant tensor.
There exist $n\geq1$, an abelian variety $B$ in characteristic zero
with good reduction, a rational Hodge class $\kappa$ on $B$, and a
quasi-isogeny $a:A_0^n\to B_0$ such that
\begin{equation}\label{eq:transport-class}
 (aj)^*\kappa_{0,v}=\gamma_{0,v}\qquad\text{for every }v,
\end{equation}
where $j:A_0\to A_0^n$ includes the first factor.  One may require either:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $B/\Qbar$ is CM;
\item for a specified weakly admissible filtration $F$ on
$D_A=H^1_{\cris}(A_0/W(k))[1/p]$ in the original $G$-filtration orbit,
\begin{equation}\label{eq:transport-filtration}
 a^*\Fil^1H^1_{\dR}(B/K)=(F^1)^{\oplus n}
\end{equation}
over a finite extension $K/K_0$.  Here the filtered isocrystal and
its tensors are assumed to descend to a finite extension $L/\Qp$,
with underlying isocrystal over its maximal unramified subfield $L_0$.
\end{enumerate}
In \textup{(ii)}, Betti classes are interpreted through a complex
embedding.  Their specializations are those of the canonical Shimura
tensors.  The assertion holds simultaneously for a finite family of
classes $\gamma$.
\end{proposition}

\begin{proof}
The group $G_{\Qp}$ need not be quasi-split, as required for the form
of Kisin--Zhou's lifting theorem used here.  We first arrange this
hypothesis by restriction of scalars.
Choose a totally real field $P$ whose completions at $p$ split
$G_{\Qp}$, and set
\[
 J=\bigl(\Res_{P/\Q}G_P\bigr)
       \mathop{\times}_{\Res_{P/\Q}\Gm}\Gm,
\]
where the last map is diagonal.  Thus $J$ is the restriction of
scalars with one common similitude multiplier, and $J_{\Qp}$ is
quasi-split.  The trace polarization and diagonal Hodge homomorphism
give its Hodge-type datum.  By
\cite[Propositions~5.3.8 and~2.1.9]{KZ25b}, it admits the strongly
admissible integral model needed for their lifting results, including
at $p=2$, with Hodge representation
\[
 W\simeq(V\otimes_\Q P)^{\oplus m}.
\]
Put $n=m[P:\Q]$.  At the diagonal Hodge point the corresponding
abelian variety $C$ admits a quasi-isogeny $f:A^n\to C$.
After finite extension this point extends to the integral model;
write $x$ for its reduction and $f_0:A_0^n\to C_x$ for the
specialized quasi-isogeny.

Choose a basis of $P$ beginning with $1$, so the first factor of $A^n$
maps to $v\mapsto(v\otimes1,0,\ldots,0)$ in $W$.  Extend the
alternating form underlying $\gamma$ by the normalized trace
\[
 \eta=[P:\Q]^{-1}\Tr_{P/\Q}(\gamma_P)
                \circ\operatorname{pr}_1^{\otimes 2r}.
\]
With its Tate twist, this is a rational $J$-invariant tensor, and
$j^*f^*\eta_C=\gamma$.  Use the polarization to remove the Tate twist
and include the resulting tensor among the structure tensors.

For \textup{(i)}, \cite[Theorem~2.2.7]{KZ25b} gives a CM lift $B$
of a point in the tensor isogeny class of $x$, with marking
$b:C_x\to B_0$.

For \textup{(ii)}, transport $F^{\oplus n}$ to $D_x$ using $f_0$.
The diagonal map $G\to J$ puts it in the required cocharacter orbit;
finite descent and Colmez--Fontaine make it admissible \cite{CF00}.
The realization argument in the proof of
\cite[Theorem~2.2.7, p.~14]{KZ25b} applies to this filtration:
the affine Deligne--Lusztig map of their Theorem~2.2.5 supplies the
point in the isogeny class, and their Proposition~2.2.3 supplies its
lift.  Thus we obtain $B$ and a marking $b:C_x\to B_0$ with the
prescribed filtration.

In both cases the marking preserves the structure tensors in every
realization.  Set $a=bf_0$, and let $\lambda\in\Q^\times$ be the
polarization multiplier of $b$.  Tensor compatibility gives
$(aj)^*\eta_{B,0,v}=\lambda^r\gamma_{0,v}$, so
$\kappa=\lambda^{-r}\eta_B$ gives \eqref{eq:transport-class} in
every realization.
\end{proof}


\clearpage
\begin{thebibliography}{DOR10}
\small
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
\setlength{\parskip}{0pt}
\bibitem[And92]{And92} Y.~Andr\'e,
\emph{Une remarque \`a propos des cycles de Hodge de type CM},
in S.~David (ed.), S\'eminaire de Th\'eorie des Nombres, Paris, 1989--90,
Progress in Mathematics 102, Birkh\"auser, 1992, pp.~1--7.

\bibitem[Bla94]{Bla94} D.~Blasius,
\href{https://doi.org/10.1090/pspum/055.2/1265557}{\emph{A $p$-adic property of Hodge classes on abelian varieties}},
in U.~Jannsen, S.~Kleiman, and J.-P.~Serre (eds.), Motives, Part~2,
Proceedings of Symposia in Pure Mathematics 55,
American Mathematical Society, 1994, pp.~293--308.

\bibitem[CF00]{CF00} P.~Colmez and J.-M.~Fontaine,
\href{https://doi.org/10.1007/s002220000042}{\emph{Construction des repr\'esentations $p$-adiques semi-stables}},
Inventiones Mathematicae 140 (2000), 1--43.

\bibitem[Del82]{Del82} P.~Deligne,
\href{https://www.jmilne.org/math/Documents/Deligne82.pdf}{\emph{Hodge cycles on abelian varieties}}
(notes by J.~S.~Milne),
in P.~Deligne, J.~S.~Milne, A.~Ogus, and K.-y.~Shih,
Hodge Cycles, Motives, and Shimura Varieties,
Lecture Notes in Mathematics 900, Springer, 1982, pp.~9--100.

\bibitem[DOR10]{DOR10} J.-F.~Dat, S.~Orlik, and M.~Rapoport,
\href{https://doi.org/10.1017/CBO9780511762482}{\emph{Period Domains over Finite and $p$-adic Fields}},
Cambridge Tracts in Mathematics 183, Cambridge University Press, 2010.

\bibitem[Ill15]{Ill15} L.~Illusie,
\href{https://doi.org/10.1007/978-88-7642-515-8_5}{\emph{Grothendieck at Pisa: crystals and Barsotti--Tate groups}},
in U.~Zannier (ed.), Colloquium De Giorgi 2013 and 2014,
Publications of the Scuola Normale Superiore 5,
Edizioni della Normale, 2015, pp.~79--107.

\bibitem[Kat81]{Kat81} N.~M.~Katz,
\href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf}{\emph{Serre--Tate local moduli}},
in J.~Giraud, L.~Illusie, and M.~Raynaud (eds.),
Surfaces alg\'ebriques (Orsay, 1976--78),
Lecture Notes in Mathematics 868, Springer, 1981, pp.~138--202.

\bibitem[KZ25]{KZ25b} M.~Kisin and R.~Zhou,
\href{https://arxiv.org/abs/2505.02165v1}{\emph{Strongly compatible systems associated to semistable abelian varieties}},
preprint (2025), arXiv:2505.02165.

\bibitem[Mil86]{Mil86} J.~S.~Milne,
\href{https://www.jmilne.org/math/xnotes/AVs.pdf}{\emph{Abelian varieties}},
in G.~Cornell and J.~H.~Silverman (eds.), Arithmetic Geometry,
Springer, 1986, pp.~103--150.

\bibitem[Mil99]{Mil99} J.~S.~Milne,
\href{https://www.jmilne.org/math/articles/1999aP.pdf}{\emph{Lefschetz classes on abelian varieties}},
Duke Mathematical Journal 96 (1999), 639--675;
\href{https://www.jmilne.org/math/articles/add/1999a.pdf}{erratum to Theorem~5.9}.

\bibitem[Mil08]{Mil08} J.~S.~Milne,
\href{https://www.jmilne.org/math/articles/2007e.pdf}{\emph{The Tate conjecture over finite fields (AIM talk)}},
notes, revised 2008.

\bibitem[Mil09]{Mil09} J.~S.~Milne,
\href{https://www.jmilne.org/math/articles/2009b.pdf}{\emph{Rational Tate classes}},
Moscow Mathematical Journal 9 (2009), 111--141.

\bibitem[Mil20]{Mil20} J.~S.~Milne,
\href{https://arxiv.org/abs/2010.08857v2}{\emph{Hodge classes on abelian varieties}},
preprint (2020), arXiv:2010.08857.

\bibitem[Moo98]{Moo98} B.~Moonen,
\href{https://doi.org/10.1017/CBO9780511662010.008}{\emph{Models of Shimura varieties in mixed characteristics}},
in A.~J.~Scholl and R.~L.~Taylor (eds.),
Galois Representations in Arithmetic Algebraic Geometry,
London Mathematical Society Lecture Note Series 254,
Cambridge University Press, 1998, pp.~267--350.

\bibitem[OAI26:Milne]{OAI26:Milne}
OpenAI,
\emph{Milne's rationality conjecture for abelian varieties},
\href{https://github.com/openai/math/blob/main/preprints/Milnes-rationality-conjecture-for-abelian-varieties-October-7-2026/paper.pdf}{OpenAI Math Release preprint},
2026.


\bibitem[RV14]{RV14} M.~Rapoport and E.~Viehmann,
\href{https://arxiv.org/abs/1401.2849}{\emph{Towards a theory of local Shimura varieties}},
M\"unster Journal of Mathematics 7 (2014), 273--326.


\end{thebibliography}
\end{document}